\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}

\newtheorem{cor}[thm]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\numberwithin{equation}{section}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\jumpProof}[1]{\hyperref[#1]{\textup{Proof}}}
\allowdisplaybreaks[1]
\title[The weighted sum at negative sixty-four]{A Watson boundary and normalized prime dilations\\ for a weighted binomial sum at negative sixty-four}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 27, 2026}
\keywords{Central binomial coefficients, Watson summation, supercongruence, Legendre polynomials, restricted power series}
\subjclass[2020]{Primary 11A07, 11B65. Secondary 11B68, 33C45}
\hypersetup{pdftitle={A Watson boundary and normalized prime dilations for a weighted binomial sum at negative sixty-four},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\newcommand{\B}{\mathcal B}
\newcommand{\E}{\mathcal E}
\newcommand{\ph}{\varphi}
\newcommand{\R}{\mathcal R}
\begin{document}
\begin{abstract}
We transform the weighted binomial sum in Sun's Conjecture 30 into a truncated Legendre polynomial average. We derive the integer divisibility and both normalized dilation laws, including the first residue of each quotient for every multiplier. The full quotient involves a Bernoulli number and the half quotient an Euler number. A difference operator on restricted series leaves two remainders. Even and odd terminating parameters annihilate them separately. At three an integral exponential series gives the extra convergence needed for division.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
In Conjecture~30 of \cite[pp.~26--27]{sun}, Z.-W. Sun asks for the effect of dilation on two truncations of one sum. The predicted denominators can contain arbitrarily many additional powers of the dilating prime. Throughout, $p$ denotes a prime, $\mathbb Q_p$ is the completion of $\mathbb Q$ for the valuation $v_p(p)=1$, and $\Zp$ is its valuation ring. We put $v_p(0)=+\infty$. For $a,b\in\mathbb Q_p$ the notation $a\equiv b\pmod{p^\ell}$ means $v_p(a-b)\ge\ell$. For nonnegative $k$ and positive $N$ set
\[
 B_k=\binom{2k}k,\qquad C_k=\binom{3k}k,\qquad
 A_k=B_k^4 C_k,\qquad P(k)=28k^2+18k+3,
\]
\[
 S_N=\sum_{k=0}^{N-1} P(k)\frac{A_k}{(-64)^k},
 \qquad T_n=S_{(n+1)/2}\quad(n\text{ positive and odd}).
\]
Use $\B_i$ and $\E_i$ for the coefficients of $z^i/i!$ in $z/(e^z-1)$ and $1/\cosh z$, respectively. Set $\chi_p=(-1)^{(p-1)/2}$ for an odd prime $p$. An empty sum is zero and an empty product is one. We use the generalized binomial polynomial $\binom Xj=X(X-1)\cdots(X-j+1)/j!$ for $j\ge0$. In particular the coefficient conventions give $\B_0=\E_0=1$, $\B_1=-1/2$ and $\E_2=-1$.

\subsection*{Main results}
\begin{thm}[Full lengths]\label{full}
For every prime $p>3$ and every integer $n\ge1$, the quotient below belongs to $\Zp$ and satisfies
\[
 \frac{(-64)^n(S_{pn}-p^2S_n)}{(pn)^5 A_n}
 \equiv \frac{14}{3}\B_{p-3}\pmod p .
\]
\hfill\jumpProof{pfull}
\end{thm}
\begin{thm}[Half lengths]\label{half}
For every odd prime $p$ and every positive odd integer $n=2a+1$, the following quotient belongs to $\Zp$ and satisfies
\[
 \frac{(-64)^a(T_{pn}-p^2T_n)}{p^4 n^3 A_a}
 \equiv 6\chi_p(3a+1)\E_{p-3}\pmod p .
\]
\hfill\jumpProof{phalf}
\end{thm}
\begin{cor}[Prime truncations]\label{prime}
For every odd prime $p$ one has
\begin{align*}
 S_p&\equiv 3p^2-\tfrac72 p^5\B_{p-3}\pmod {p^6},\\
 T_p&\equiv 3p^2+6\chi_p p^4\E_{p-3}\pmod {p^5}.
\end{align*}
\hfill\jumpProof{pprime}
\end{cor}
\begin{thm}[Integer divisibility]\label{int}
For every integer $n>1$ one has
\[
 (2n+1)n^2 B_n^2\ \bigm|\ (-64)^{n-1}S_n .
\]
\hfill\jumpProof{pint}
\end{thm}

Corollary~\ref{prime} supplies the two prime evaluations and serves to compute the constants in the proofs of Theorems~\ref{full} and~\ref{half}. In particular, there is no appeal to a conjectured calibration. The two quotient evaluations extend the integrality asked for in \cite[Conjecture~30(i)]{sun}. In fact the normalizing powers of $-64$ are units at the primes in question, and $B_a=\binom{n-1}{(n-1)/2}$ when $n=2a+1$. Theorem~\ref{int} concerns the last clause, printed with a second label (ii) in \cite{sun}.

Au \cite[Example IX]{au} uses a Watson summation pair for the related inverse series with numerator $28k^2-18k+3$. Its gamma products suggested reversing the summation direction and looking for a finite boundary with a free truncation length. We verify the transformation directly. Our companion work on Sun's Conjecture~31 \cite{comp} also uses division of restricted series. Its polynomial shifts do not give the present truncations. Here the two remainders are detected by the parity of a Legendre polynomial, and the leading coefficient for division can be a nonunit. These distinctions matter at the smallest odd prime.

\section{Proof strategy and dependencies}
The finite transformation first isolates $n^2 B_n^2$. The left branch below computes the calibration constants by finite harmonic sums. The right branch treats every multiplier and controls denominators before any specialization. The prime formulas can therefore be checked independently of the analytic division.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 box/.style={draw,rounded corners=2pt,align=center,font=\small,inner sep=4pt,text width=3.65cm},
 main/.style={box,very thick,fill=black!6},ext/.style={box,dashed,draw=citeblue}]
\node[ext] (a) at (-4.6,0) {Watson pair\\Au \cite[Example IX]{au}};
\node[box] (b) at (0,0) {Finite boundary\\Lemma~\ref{bound}};
\node[main] (d) at (4.6,0) {Integer divisibility\\Theorem~\ref{int}};
\node[box] (e) at (-4.6,-1.7) {Harmonic moments\\Lemmas~\ref{hm}, \ref{bc}};
\node[box] (l) at (0,-1.7) {Legendre moments\\Lemma~\ref{leg}};
\node[box] (g) at (4.6,-1.7) {Unit products\\Lemma~\ref{units}};
\node[main] (c) at (-4.6,-3.4) {Prime evaluations\\Corollary~\ref{prime}};
\node[box] (s) at (0,-3.4) {Exact telescoping\\Lemma~\ref{tele}};
\node[box] (j) at (4.6,-3.4) {Division\\Lemma~\ref{div}};
\node[main] (u) at (-2.3,-5.2) {Full lengths\\Theorem~\ref{full}};
\node[main] (v) at (2.3,-5.2) {Half lengths\\Theorem~\ref{half}};
\draw[->,dashed,citeblue] (a)--(b);
\foreach \src/\dst in {b/d,e/c,l/s,g/j,j/s,c/u,s/u,s/v}
 \draw[->] (\src)--(\dst);
\draw[->] (l.south west) -- (-2.15,-2.65) -- ([yshift=4pt]c.east);
\draw[->] (b.south west) -- (-2.30,-.80) -- (-2.30,-2.57) -- (c.north east);
\draw[->] (c.south west) -- (-6.8,-4.2) -- (-6.8,-6.2) -| (v.south);
\end{tikzpicture}
\end{center}
Thin boxes denote internal steps and shaded boxes the main results. A dashed arrow indicates motivation only. For legibility, the direct uses of Lemma~\ref{bound} in both final theorems and of Lemma~\ref{units} in Lemma~\ref{tele} and Theorem~\ref{half} are recorded here. The direct use of Lemma~\ref{bound} in Corollary~\ref{prime} is shown separately. The two moment lemmas use the same elementary harmonic identities, with Lemma~\ref{hm} feeding Lemma~\ref{bc}.

\section{The finite boundary}
Put $(z)_j=\prod_{i=0}^{j-1}(z+i)$ and $h_j=B_j/4^j=(1/2)_j/j!$. For $r\ge0$ set
\[
 t_j(z)=h_j\frac{(z)_j(1-z)_j}{(j!)^2},\qquad
 U_r(z)=\sum_{j=0}^{r-1}t_j(z).
\]
In particular $U_r(z)=U_r(1-z)$.
\begin{lemma}\label{bound}
For every integer $n\ge1$ and every odd $m=2a+1\ge1$,
\[
 S_n=12 n^2h_n^2 U_n(2n),\qquad
 T_m=3m^2 h_a^2 U_{a+1}(-m).
\]
\end{lemma}
\begin{proof}
Put $b(n,j)=n^2h_n^2t_j(2n)$ and
\[
 g(n,j)=-\frac{(4n+1)j^3 b(n,j)}{2n^2(2n-j)(2n-j+1)}.
\]
For $0\le j<n$ one has
$b(n+1,j)-b(n,j)=g(n,j+1)-g(n,j)$.
Indeed the two ratios of $b$ for an increment in $n$ or $j$ are
\[
 \frac{(2n+1)^2(2n+j)(2n+j+1)}
 {4n^2(2n-j)(2n-j+1)},\qquad
 -\frac{(j+1/2)(2n+j)(2n-j-1)}{(j+1)^3}.
\]
Substitution and multiplication by $4n^2(2n-j)(2n-j+1)$ reduce the identity to
\begin{align*}
 &(2n+1)^2(2n+j)(2n+j+1)-4n^2(2n-j)(2n-j+1)\\
 &\qquad=2(4n+1)\big((j+1/2)(2n+j)(2n-j+1)+j^3\big).
\end{align*}
Put $V_n=\sum_{j=0}^{n-1}b(n,j)$. Summing the identity and using $g(n,0)=0$ gives
\[
 V_{n+1}-V_n=\sum_{j=0}^{n-1}\big(g(n,j+1)-g(n,j)\big)+b(n+1,n)
 =g(n,n)+b(n+1,n).
\]
The preceding ratio in $n$ at $j=n$ simplifies the right side to
\[
 g(n,n)+b(n+1,n)=\frac{P(n)}{4n^2} b(n,n).
\]
The factorial formula
\begin{equation}\label{endpoint}
 t_j(2n)=(-1)^j h_j\binom{2n+j-1}j\binom{2n-1}j
 \quad\text{gives}\quad h_n^2 t_n(2n)=\frac{A_n}{3(-64)^n}.
\end{equation}
Indeed $\binom{3n-1}n=2C_n/3$ and $\binom{2n-1}n=B_n/2$, so $h_n^2t_n(2n)=(-1)^nh_n^3 B_n C_n/3$. Multiplying the increment by $12$ yields $P(n)A_n/(-64)^n=S_{n+1}-S_n$. Since $12V_1=3=S_1$, induction gives the first identity. Take $n=a+1$ and use $(a+1)h_{a+1}=m h_a/2$ and symmetry in $z$ for the second.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{int}]\phantomsection\label{pint}
Every $t_j(2n)$ has denominator a power of two. Thus $S_n$ is divisible by $n^2 B_n^2$ in $\mathbb Z[1/2]$. Applied at $n+1$ this also shows that $S_{n+1}$ is divisible by $(2n+1)^2B_n^2$ there, since $(n+1)B_{n+1}=2(2n+1)B_n$. Furthermore
\[
 \frac{B_n C_n}{2n+1}=B_n\left(\binom{3n}n-2\binom{3n}{n-1}\right)
\]
is integral by the adjacent binomial ratio. In particular $A_n/((2n+1)B_n^2)=B_n(B_n C_n/(2n+1))$ is an integer. Subtracting $P(n)A_n/(-64)^n$ from $S_{n+1}$ shows that $S_n/B_n^2$ is divisible by $2n+1$ in $\mathbb Z[1/2]$. It is also divisible by $n^2$ there, so coprimality gives the product of these two factors. This accounts for every odd prime after clearing the denominator.

For the prime two let $s(k)$ count binary ones. Counting even factors gives $v_2(k!)=k-s(k)$ and $v_2(B_k)=s(k)$. Now
$v_2(n)+s(n)=1+s(n-1)\le1+s(k)+n-1-k$.
Writing $d=n-1-k$, each summand after clearing powers of $-64$ has valuation at least $4s(k)+6d\ge 2(1+s(k)+d)$ since $s(k)+2d\ge1$ for $n>1$. The displayed lower bound dominates $2(v_2(n)+s(n))=v_2(n^2 B_n^2)$. This proves Theorem~\ref{int}.
\end{proof}

\begin{lemma}\label{leg}
For $m\ge0$, the complete sum $\sum_{j=0}^m t_j(-m)$ equals $h_{m/2}^2$ for $m$ even and zero for $m$ odd. For odd $m$ one also has $\sum_{j=0}^m j t_j(-m)<0$.
\end{lemma}
\begin{proof}
Define $P_m(X)$ by $\sum_{m\ge0}P_m(X)s^m=(1-2Xs+s^2)^{-1/2}$ in this proof. For this proof only, $s,y,Z$ are formal variables, with $Z$ invertible. Using $(1+w)^{-1/2}=\sum_{j\ge0}(-1)^j h_jw^j$ gives
\[
 ((1-s)^2+4ys)^{-1/2}
 =\sum_{j\ge0}(-1)^j 4^j h_j y^js^j(1-s)^{-2j-1}.
\]
Taking the coefficient of $s^m$ gives
\[
 P_m(1-2y)=\sum_{j=0}^m(-1)^j\binom mj\binom{m+j}j y^j ,
\]
since $4^j h_j\binom{m+j}{2j}=\binom mj\binom{m+j}j$.
Set $X=(Z+Z^{-1})/2$ and $y=(1-X)/2$. The constant coefficient in $Z$ of $y^j$ is $h_j$ by the binomial expansion of $(1-Z)^j(1-Z^{-1})^j/4^j$. Factoring the generating series into $(1-Zs)^{-1/2}(1-s/Z)^{-1/2}$ proves the first claim. Applying $y\,d/dy$ instead gives $(X-1)P_m'(X)$. For odd $m$, the odd part $XP_m'(X)$ has zero constant coefficient. The derivative series is $s(1-Zs)^{-3/2}(1-s/Z)^{-3/2}$, whose constant coefficient at $s^{2b+1}$ is $((3/2)_b/b!)^2>0$. In particular the moment needed below has the exact value
\[
 \sum_{j=0}^{2b+1}j\,t_j(-2b-1)=-\left(\frac{(3/2)_b}{b!}\right)^2 .
\]
\end{proof}
\section{Prime evaluations}
We evaluate both prime truncations before using any analytic continuation. Throughout this section until the check at three let $p\ge5$ be prime, $h=(p-1)/2$ and $\beta=\B_{p-3}$. Write
\[
 H_m^{(d)}=\sum_{i=1}^m i^{-d},\quad H_m=H_m^{(1)},\quad
 H=H_h,\quad J=H_h^{(2)},\quad K=H_h^{(3)}.
\]
\begin{lemma}\label{hm}
With the above notation,
\begin{align*}
 K&\equiv-2\beta\pmod p,& J&\equiv\tfrac73p\beta\pmod{p^2},\\
 B_p/2&\equiv 1-\tfrac23p^3\beta\pmod{p^4},&
 \sum_{j=1}^h \frac{(-1)^j}{j^2}&\equiv 2\chi_p\E_{p-3}\pmod p.
\end{align*}
\end{lemma}
\begin{proof}
The Bernoulli polynomials $\B_d(X)$ are defined by multiplying the generating series of $\B_d$ by $e^{Xz}$. Coefficient comparison gives
$\B_d(X+1)-\B_d(X)=dX^{d-1}$ and $\B_d(1/2)=(2^{1-d}-1)\B_d$. Up to index $p-2$ their coefficients are $p$-integral by the recursion from the generating series. Hence Fermat's theorem gives
\[
 K\equiv\frac{\B_{p-3}(h+1)-\B_{p-3}}{p-3}
 \equiv\frac{(7-1)\beta}{-3}\pmod p .
\]
In the last step $2^{1-(p-3)}\equiv 8\bmod p$, so $\B_{p-3}(1/2)-\B_{p-3}\equiv 6\beta\bmod p$.
For $H_{p-1}^{(2)}$ pair $i$ with $p-i$ first over $1\le i\le h$ and then over the even $i$. Expansion gives
\[
 2J+2pK\equiv H_{p-1}^{(2)}\equiv J/2+pK/4\pmod {p^2}.
\]
Indeed $(p-i)^{-2}\equiv i^{-2}+2pi^{-3}\pmod {p^2}$, and substituting $i=2j$ in the second pairing divides these two powers by four and eight. Subtracting gives $3J/2\equiv -7pK/4\pmod{p^2}$. Inserting $K\equiv-2\beta$ proves the stated value of $J$ and gives $H_{p-1}^{(2)}\equiv 2p\beta/3\pmod{p^2}$. Pairing $i$ with $p-i$ in the full reciprocal sum gives $2H_{p-1}\equiv-pH_{p-1}^{(2)}\pmod {p^3}$ since $H_{p-1}^{(3)}\equiv0\pmod p$. Consequently the product $B_p/2=\prod_{i=1}^{p-1}(1+p/i)$ has logarithm
$pH_{p-1}-p^2H_{p-1}^{(2)}/2$ modulo $p^4$, as claimed. Terms of order $d\ge4$ have valuation at least $d-v_p(d)\ge4$.

Finally the Euler polynomials $e_d(X)$ with generating function $2e^{Xz}/(e^z+1)$ satisfy $e_d(X+1)+e_d(X)=2X^d$ and $e_d(1/2)=2^{-d}\E_d$. For positive even $d$, reflection $e_d(1-X)=(-1)^de_d(X)$ gives $e_d(1)=0$. Sum the alternating difference for $d=p-3$ from $1$ to $h$ and use $h+1\equiv1/2$ and $2^{-(p-3)}\equiv4\pmod p$. Explicitly,
\[
 2\sum_{j=1}^{h}(-1)^j j^{p-3}
 =(-1)^h e_{p-3}(h+1)-e_{p-3}(1)
 \equiv 4\chi_p\E_{p-3}\pmod p .
\]
Euler polynomials have coefficients in $\mathbb Z[1/2]$, as follows by the triangular recurrence from the difference equation. Since $j^{p-3}\equiv j^{-2}\pmod p$ in this range, this proves the last congruence.
\end{proof}

\subsection{The half truncation}
Set $R=h_h^2$ and $L=\sum_{j=1}^h(-1)^j/j^2$. We use the binomial sums
\begin{equation}\label{ident}
 \sum_{j=1}^m\frac{(-1)^j}j\binom mj=-H_m,\qquad
 \sum_{j=1}^m\frac{(-1)^j}{j^2}\binom mj=-\frac{H_m^2+H_m^{(2)}}2.
\end{equation}
Indeed, decompose $\prod_{i=1}^m(1-u/i)^{-1}$ into partial fractions with coefficients $(-1)^{j-1}\binom mj$ at $(1-u/j)^{-1}$ by substitution at the poles. The coefficients of $u,u^2$ give the identities.

For $D_m(X)=\sum_{j=1}^m(-1)^j\binom Xj/j$ we also have
\[
 D_m'(m)= H_m^{(2)}+2\sum_{j=1}^{m}\frac{(-1)^j}{j^2}.
\]
In fact Pascal's identity gives
$D_m(X)-D_m(X-1)=((-1)^m\binom{X-1}m-1)/X$.
The polynomial $\binom{X-1}m$ vanishes at $X=m$ and its derivative there is $(m-1)!/m!=1/m$. Differentiating the difference equation thus gives
\[
 D_m'(m)-D_m'(m-1)=\frac{1+(-1)^m}{m^2}.
\]
The extra summand of $D_m$ compared to $D_{m-1}$ contributes $(-1)^m/m^2$ at the derivative point $m-1$. Adding the two increments and summing from $1$ to $m$ proves the formula.

More generally, pairing the factors with opposite shifts gives, for $j\ge1$,
\[
 \frac{(z)_j(1-z)_j}{(j!)^2}
 =\frac{z(j-z)}{j^2}\prod_{i=1}^{j-1}\frac{(i+z)(i-z)}{i^2}.
\]
At $z=-p$ and $1\le j\le h$ the product is $1\bmod p^2$ while the leading factor is divisible by $p$. Thus
\[
 t_j(-p)\equiv -\frac{p h_j}j(1+p/j)\pmod {p^3}.
\]
We can therefore substitute $h_j=(-1)^j\binom{h-p/2}j$ and expand about $h$. Keeping one derivative in the term multiplied by $p$ gives
\begin{align*}
 U_{h+1}(-p)
 &\equiv 1-pD_h(h)+\tfrac12p^2D_h'(h)
         -p^2\sum_{j=1}^h\frac{(-1)^j}{j^2}\binom hj\\
 &\equiv 1+pH+\tfrac12p^2(J+2L)+\tfrac12p^2(H^2+J)\pmod{p^3}.
\end{align*}
Combining like terms yields
\[
 U_{h+1}(-p)\equiv
 1+pH+p^2(H^2/2+J+L)\pmod{p^3}.
\]
On the other hand $R=\prod_{i=1}^h(1-p/(2i))^2$ is
$1-pH+p^2(H^2/2-J/4)$ modulo $p^3$. Thus $R U_{h+1}(-p)\equiv 1+p^2 L\pmod{p^3}$, using $J\equiv0\pmod p$.
Lemmas~\ref{bound} and~\ref{hm} now give the half truncation in Corollary~\ref{prime}.

\subsection{Two moments for the full truncation}
The full sum includes terms beyond $h$. We need one derivative of a polynomial interpolating the second identity in \eqref{ident}.
\begin{lemma}\label{bc}
The full moments satisfy
\begin{align*}
 D&:=\sum_{j=1}^{p-1}\frac{h_j}{j^2}
 \equiv -\frac{H^2+J}{2}+\frac74p\beta\pmod{p^2},\\
 M&:=\sum_{j=1}^{p-1}\frac{h_j H_{j-1}^{(2)}}{j}
 \equiv\frac{H^3-\beta}{6}\pmod p .
\end{align*}
\end{lemma}
\begin{proof}
Write $[y^d]G$ for the coefficient of $y^d$ in a polynomial or series $G$. Let $\mathbb F_p=\mathbb Z/p\mathbb Z$. Write $f(X)=\sum_{j=1}^{p-1}(-1)^j\binom Xj/j^2$. Then
$D=f(h-p/2)\equiv f(h)-(p/2)f'(h)\pmod{p^2}$.
Any polynomial of degree at most $p-1$ over $\mathbb F_p$ is the sum of its values at $m$ times $1-(X-m)^{p-1}$. Differentiation yields
\[
 f'(h)=\sum_{m\ne h}\frac{f(m)}{h-m}
 =\frac12\sum_{m\ne h}\frac{H_m^{(2)}}{m-h}
 \qquad\text{in }\mathbb F_p .
\]
Here the $H_m^2$ terms from \eqref{ident} cancel in pairs because $H_{p-1-m}\equiv H_m\pmod p$. Interchanging the two finite sums gives
\[
 f'(h)\equiv-\tfrac12\sum_{j=1}^{p-1}\frac{\mathcal H(h-j)}{j^2}\pmod p,\qquad
 \mathcal H(X)=\frac{\B_{p-1}(X+1)-\B_{p-1}}{p-1}.
\]
Indeed $\mathcal H(0)=0$ and the backward difference is $X^{p-2}$, so $\sum_{m=0}^{j-1}(h-m)^{p-2}=\mathcal H(h)-\mathcal H(h-j)$. The $m=h$ term is zero, the full sum over $m$ vanishes, and the constant term $\mathcal H(h)$ drops out after summation over $j$. The possibly nonintegral Bernoulli constant cancels in $\mathcal H$.
For a monomial $j^d$ of $\mathcal H(h-j)$, the sum against $1/j^2$ is $\sum_{j=1}^{p-1}j^{d-2}$. This vanishes modulo $p$ unless $p-1\mid d-2$. The degree bound $0\le d\le p-1$ leaves only $d=2$, with sum $-1$. Differentiating the Bernoulli generating function twice gives
\[
 [j^2]\mathcal H(h-j)
 =\frac{\binom{p-1}2}{p-1}\B_{p-3}(h+1).
\]
Therefore
\[
 f'(h)\equiv\frac{p-2}{4}\B_{p-3}(h+1)\equiv-\frac72\beta\pmod p .
\]
This proves the formula for $D$.

For the second assertion reduce $h_j$ to $(-1)^j\binom hj$.
Write $H_m(a,b)=\sum_{1\le i<j\le m} i^{-a}j^{-b}$. The binomial transform of $H_{j-1}^{(2)}$ with signs $(-1)^j$ at length $i$ is
\[
 \sum_{j=1}^i(-1)^j\binom ij H_{j-1}^{(2)}
 =\sum_{\ell=1}^{i-1}\frac{(-1)^{\ell+1}}{\ell^2}\binom{i-1}{\ell}
 =\frac{H_{i-1}^2+H_{i-1}^{(2)}}2.
\]
The first equality sums the alternating tail by Pascal's identity. Multiply by $1/i$ and sum to $h$. As $\sum_{i=j}^h \binom ij/i=\binom hj/j$, this gives
\[
 M\equiv \frac{H^3-3HJ+2K}{6}+H_h(2,1)\pmod p.
\]
Indeed $H_{i-1}^2+H_{i-1}^{(2)}$ is twice the sum of the terms with two distinct indices below $i$ plus twice the sum with two equal indices. For $1\le a<b<c\le h$ put $E_3=\sum_{a<b<c}1/(abc)$, with those bounds understood. Expanding $H^3$ gives
\[
 H^3=6E_3+3\sum_{a\ne b}\frac{1}{a^2 b}+K
     =6E_3+3JH-2K
\]
where the indices in the middle sum run from $1$ to $h$. The equal-index terms in the binomial transform yield $\sum_{i\le h}H_{i-1}^{(2)}/i=H_h(2,1)$. To evaluate it, first sum $i^{p-3}$ for $i<j$ using $\B_{p-2}(j)$ and multiply by $j^{p-2}$. In detail,
\[
 H_{p-1}(2,1)\equiv
 \sum_{j=1}^{p-1}j^{p-2}\frac{\B_{p-2}(j)-\B_{p-2}}{p-2}\pmod p.
\]
The polynomial after $j^{p-2}$ has zero constant term and degree $p-2$. The resulting exponents range from $p-1$ to $2p-4$, so only the linear term of that polynomial survives. Its coefficient is $\B_{p-3}$ and the sum of $j^{p-1}$ is $-1$ modulo $p$. Thus
$H_{p-1}(2,1)\equiv-\beta\pmod p$.
Splitting at $h$ and reversing the upper indices gives
$H_h(2,1)-H_h(1,2)-JH\equiv-\beta\pmod p$.
Their sum $H_h(2,1)+H_h(1,2)=JH-K$ is $2\beta$ modulo $p$. This gives $H_h(2,1)\equiv\beta/2$ and finishes the calculation.
\end{proof}

\begin{proof}[Completion of Corollary~\ref{prime}]\phantomsection\label{pprime}
For $z\in p\Zp$ the exact product
\[
 t_j(z)=h_j\,\frac zj(1-z/j)\prod_{i=1}^{j-1}(1-z^2/i^2)
 \qquad (1\le j<p)
\]
has expansion
\[
 t_j(z)\equiv h_j\left(\frac zj-\frac{z^2}{j^2}
 -\frac{z^3}j H_{j-1}^{(2)}\right)\pmod {p^4}.
\]
Subtracting twice the value at $p$ from the value at $2p$ cancels the linear term. The quadratic and cubic factors are $2^2-2=2$ and $2^3-2=6$. Restoring the term $j=0$ gives $U_p(2p)\equiv2U_p(p)-1-2p^2D-6p^3M\pmod {p^4}$.
By symmetry and Lemma~\ref{leg}, $U_p(p)=R$. Consequently
\[
 U_p(2p)-R^2\equiv -(R-1)^2-2p^2D-6p^3M
 \equiv p^2 J-\tfrac52p^3\beta\equiv-\tfrac16 p^3\beta\pmod {p^4}.
\]
Here $(R-1)^2\equiv p^2 H^2-p^3 H^3$ using $p\mid J$.
Because $(-1)^h B_h=\prod_{i=1}^h(1-p/i)$, we get
\[
 \frac{R}{(-1)^h B_h}\equiv 1+\frac{p^2 J+p^3 K}{4}
 \equiv 1+\frac{p^3\beta}{12}\pmod {p^4}
\]
by subtracting logarithms. More explicitly the degree-$d$ term of the logarithm of this ratio is
\[
 \frac{p^d}{d}(1-2^{1-d})H_h^{(d)} .
\]
Degree one vanishes, degrees two and three are as displayed, and all $d\ge4$ have valuation at least four. The logarithm has valuation at least three, so exponentiation leaves the correction unchanged at precision four. Now $R=B_h^2/4^{p-1}$ and $4h_p^2=(B_p/2)^2/4^{2p-2}$. With Lemma~\ref{hm} this gives
\[
 4 h_p^2 R^2=(B_p/2)^2(R/B_h)^4\equiv 1-p^3\beta\pmod{p^4}.
\]
This yields $4h_p^2U_p(2p)\equiv1-7p^3\beta/6\pmod{p^4}$ as needed. Finally at $p=3$ direct substitution gives
\[
 \frac{S_3-27+7\cdot3^5/2}{3^6}=\frac{529}{256},\qquad
 \frac{T_3-27+6\cdot3^4}{3^5}=\frac74 .
\]
Together with the preceding half calculation this proves Corollary~\ref{prime}.
\end{proof}
\section{Removing the multiples of the prime}
Let $p$ be odd. We work in $\R=\Zp\langle x,r\rangle$, the ring of power series with integral coefficients tending to zero as total degree increases. The valuation of a series is the infimum of its coefficient valuations. Substitution of integral constants and translations preserve this ring by polynomial approximation. A restricted series in one variable over $\mathbb Q_p$ vanishing on all nonnegative integers is zero. In fact the first nonzero coefficient would dominate near zero after removal of the corresponding monomial. We use this fact successively for several variables.

We use the power series $\log(1+z)=\sum_{i\ge1}(-1)^{i-1}z^i/i$ and $\exp(z)=\sum_{i\ge0}z^i/i!$. They converge for $v_p(z)\ge1$ because $p$ is odd, $v_p(i)\le\log_p i$ and $v_p(i!)=\sum_{d\ge1}\lfloor i/p^d\rfloor\le i/(p-1)$. The same estimates apply in the coefficient norm. Define the functions below first at nonnegative integer arguments. The lemma proves their extension before any use of a negative or fractional argument. For $g(u)=\prod_{j=1}^{p-1}(1+pu/j)$ write
\[
 F(b)=\sum_{i=0}^{b-1}\log g(i)\quad(b=0,1,\ldots),\quad
 R(b,c)=\exp(F(b+c)-F(b)-F(c)).
\]
Here $R(b,c)$ denotes a function, separate from the constant $R$ of the preceding section. Put
\[
 \ph(b)=\exp(b\log 4^{1-p})R(b,b),\quad
 W(x,r)=\ph(x)^2\ph(r)R(r,2x)R(r,-2x).
\]
In this notation $W$ uses the extension to negative arguments just indicated. Define the block sum and its discrepancy by
\begin{align}
 X(x,r)&=\sum_{i=0}^{p-1}
 \frac{(pr+1/2)_i(p(r+2x))_i(1+p(r-2x))_i}{(1+pr)_i^3},
 \nonumber\\
 A(x,r)&=W(x,r)X(x,r)-1 .\label{block}
\end{align}
This $A(x,r)$ differs from the sequence $A_n$.
For $p>3$ put $e=3$ and for $p=3$ put $e=2$.

\begin{lemma}[Unit products]\label{units}
These definitions extend to restricted series on integral arguments. For $b$ a nonnegative integer,
\[
 \ph(b)=\frac{h_{pb}}{h_b},\qquad
 \ph(b+1/2)^2=\frac{h_b^2}{h_{pb+(p-1)/2}^2},\qquad
 \ph(-x)=\ph(x)^{-1}.
\]
For every integer $r\ge0$ and indeterminate $x$,
\begin{equation}\label{blockeq}
 \ph(x)^2\sum_{i=0}^{p-1}t_{pr+i}(2px)
 = t_r(2x)(1+A(x,r)).
\end{equation}
Modulo $p^e$ the total degree of $A$ is at most $e-1$, and modulo $p^{e+1}$ it is at most three. Moreover there are constants $\eta>1/(p-1)$ and $c$ such that
\[
 v_p([r^d]A)\ge\eta d-c\qquad(d\ge0)
\]
in the coefficient ring $\Zp\langle x\rangle$.
\end{lemma}

\begin{proof}
We give details for the convergence estimate since division will lose precision. For $k\ge1$ the polynomial $s_k(b)=\sum_{i=0}^{b-1} i^k$ has degree $k+1$ and coefficients of valuation at least $-\lfloor\log_p(k+1)\rfloor$. Indeed the falling factorials $(i)_{\underline j}=i(i-1)\cdots(i-j+1)$ expand $i^k$ integrally by triangular elimination. Their discrete integrals starting at zero are $(b)_{\underline{j+1}}/(j+1)$. The leading coefficient of $s_k$ is $1/(k+1)$.

For $p\ge5$ expand
\[
 F(b)=\sum_{k\ge1}\frac{(-1)^{k-1}p^k}{k}\,H_{p-1}^{(k)}s_k(b).
\]
The terms $k=1,2$ have valuation at least three by Lemma~\ref{hm} and its proof. The term $k=3$ has valuation at least four. For $k=4$ only $p=5$ requires care. In that case the term can have valuation three in degree five, but
\[
 s_4(b)=b^5/5-b^4/2+b^3/3-b/30
\]
shows that $s_4(b+c)-s_4(b)-s_4(c)$ has integral coefficients. For $k=5$ the lower bound is four, using $p\mid H_{p-1}^{(5)}$ at five. For $k\ge6$ we have
\[
 k-v_p(k)-\lfloor\log_p(k+1)\rfloor
 \ge k-2\lfloor\log_5(k+1)\rfloor\ge4 .
\]
The last bound holds up to $k=23$ by inspection of the logarithm and persists across each subsequent power of five since the linear term grows faster. Thus $F$ converges and $\log R(b,c)$ is zero modulo $p^3$ and of degree at most three modulo $p^4$.

At three use $g(i)=1+(9/2)(i^2+i)$ to obtain
\begin{equation}\label{fthree}
 F(b)=\tfrac32(b^3-b)+
 \sum_{t\ge2}\frac{(-1)^{t-1}(9/2)^t}{t}
 \sum_{i=0}^{b-1}(i^2+i)^t .
\end{equation}
The $t$th term in the sum has degree at most $2t+1$ and valuation at least
$2t-v_3(t)-\lfloor\log_3(2t+1)\rfloor$. This is at least three for $t\ge2$. At $t=2,3$ the bounds are three and four, respectively, and the leading coefficients have valuations four and five because $2t+1$ is a unit. For $t\ge4$ the bound is at least $t+2$. Indeed $v_3(t)+\lfloor\log_3(2t+1)\rfloor\le t-2$ for $4\le t\le8$ by substitution, and $2\log_3(2t+1)\le t-2$ for $t\ge9$ by monotonicity of the difference. It follows that $\log R$ starts at order $3^2$ with degree at most three modulo $3^3$. In both cases $F$ has integral coefficients divisible by $p$, and all stated exponentials converge on the closed unit disc.

The symmetry $g(-1-i)=g(i)$ gives $F(-b)=-F(b)$ by the difference equation $F(b+1)-F(b)=\log g(b)$, first on integers and then identically. For $b\ge0$,
\[
 R(b,c)=\prod_{\substack{1\le j<pb\\p\nmid j}}(1+pc/j).
\]
This follows by summing $\log(g(i+c)/g(i))$ over $0\le i<b$ and exponentiating. Removing multiples of $p$ in $B_{pb}/B_b$ gives $R(b,b)$ and proves the first formula for $\ph$. Oddness of $F$ gives the inverse relation. For $h=(p-1)/2$, using $F(1)=0$ and $2F(1/2)=\log g(-1/2)$ yields
\[
 \ph(1/2)=4^{-h}/g(-1/2)=(-1)^h/h_h ,
\]
since $g(-1/2)=(-1)^h(1/2)_h^2/(2h)!$. Here $4^{-h}=2^{1-p}$ lies in $1+p\Zp$ and is the square root in this group of $4^{1-p}$. The ratio
\[
 \frac{\ph(x+1)}{\ph(x)}
 =\frac{\prod_{0\le i<p,\, i\ne h}(px+1/2+i)}{\prod_{j=1}^{p-1}(px+j)}
\]
holds first by cancelling factors for integral $x\ge0$, then by restricted continuation. At $x=b+1/2$ the omitted numerator factor is $p(b+1)$ and the missing denominator factor is $p(b+1/2)$. The ratio becomes
\[
 \frac{h_{pb+h}}{h_{p(b+1)+h}}\frac{b+1/2}{b+1}.
\]
Iteration proves the asserted half-integer identity.

For fixed $r\ge0$ and an indeterminate $c$, the factors of $(1+pc)_{pr}/(pr)!$ indexed by $pj$ contribute $(1+c)_r/r!$. The remaining factors give $R(r,c)$, so
\[
 \frac{(1+pc)_{pr}}{(pr)!}=\frac{(1+c)_r}{r!}R(r,c),
 \qquad
 \frac{(pc)_{pr}}{(pr)!}=\frac{(c)_r}{r!}R(r,c).
\]
The second identity follows from the first by multiplying both sides by $c/(c+r)$ for $r>0$. Both sides extend polynomially through $c=-r$. At $r=0$ the identities are immediate. Apply the second formula with $c=2x$ and the first with $c=-2x$, and use $h_{pr}=h_r\ph(r)$. This yields
\[
 t_{pr}(2px)=t_r(2x)\ph(r)R(r,2x)R(r,-2x).
\]
Multiplying by the successive ratios in \eqref{block} proves \eqref{blockeq} without division at any terminating parameter. In each summand of $X$ the denominator is a product of powers of $pr+j$ with $1\le j\le i<p$. They are all units. Expanding the factors in $px,pr$ gives a coefficient of total degree $d$ divisible by $p^d$. The estimates on $\log R$ and the linear term $(2x+r)\log4^{1-p}$ prove the stated degree bounds on $A$. In this step the term of order $j$ in the exponential of a linear form divisible by $p$ has valuation at least $j-v_p(j!)$. At three the cubic term can contribute modulo $3^3$.

It remains to check the strict slope in $r$. For a series $L$ with no constant term in $r$, a bound
\[
 v_p([r^d]L)\ge\eta d+1/(p-1)\qquad(d\ge1)
\]
gives $v_p([r^d]\exp L)\ge\eta d$ by $v_p(j!)\le j/(p-1)$. A constant term in $p\Zp\langle x\rangle$ only multiplies the exponential by a unit. We have
\[
 \log W=2\log\ph(x)+r\log4^{1-p}
       +F(2r)+F(r+2x)+F(r-2x)-4F(r).
\]
For $p\ge5$ the preceding coefficient estimates give the desired bound for some $\eta>1/(p-1)$ directly. Indeed the linear term has valuation at least one, the contributions through $k=5$ from $F$ have valuation at least three and degree at most six, and for $k\ge6$ the displayed logarithmic bound minus $1/4$ divided by $k+1$ is strictly greater than $1/4$ and tends to one.

At three the linear part of $\tfrac32(b^3-b)$ cancels from the four $F$ terms. Their cubic contribution in \eqref{fthree} is
\[
 \tfrac32\big((2r)^3+(r+2x)^3+(r-2x)^3-4r^3\big)=9r^3+36rx^2,
\] and the linear term $r\log(1/16)\equiv 3r\pmod9$. After removing $3r+9r^3$ the required strict slope follows from the bounds following \eqref{fthree}. At $t=2,3$ use the improved leading coefficients, and for $t\ge4$ use $(t+2-1/2)/(2t+1)>1/2$ together with the original logarithmic bound, whose corresponding ratio tends to one. To treat the removed terms, the Artin--Hasse exponential
\[
 E(Z)=\exp\left(\sum_{\nu\ge0}\frac{Z^{3^\nu}}{3^\nu}\right)
 =\prod_{3\nmid j,\,j\ge1}(1-Z^j)^{-\mu(j)/j}
\]
has coefficients in $\mathbb Z_3$. Here $\mu(j)$ is zero if a prime square divides $j$ and is $(-1)^k$ for a product of $k$ distinct primes, including $k=0$ at $j=1$. Taking logarithms verifies the product because $\sum_{j\mid m,\,3\nmid j}\mu(j)$ is one for a power of three and zero otherwise. The product is integral by approximating each $3$-adic exponent by nonnegative integers in each fixed binomial coefficient. Now write
\[
 \exp(3r+9r^3)=E(3r)\exp\left(-\sum_{\nu\ge2}\frac{(3r)^{3^\nu}}{3^\nu}\right).
\]
The first factor has slope at least one. For $\nu\ge2$ the coefficient of degree $3^\nu$ in the logarithm of the second factor has valuation $3^\nu-\nu\ge(2/3)3^\nu+1/2$. This is true at $\nu=2$ and the difference increases thereafter. The exponential estimate therefore gives slope $2/3$ for that factor. Taking products, including $X$, proves the lemma.
\end{proof}

\section{Eliminating the two remainders}
The difference operator below is chosen so that summation against $t_j(2x)$ leaves one boundary. The coefficient of the highest power of $r$ need not be a unit. This accounts for the convergence estimate in Lemma~\ref{units}.
\[
 \mathcal J Q=(r+1/2)(r+2x)(r+1-2x)Q(x,r+1)-r^3 Q(x,r).
\]
\begin{lemma}\label{div}
For $A$ in \eqref{block} there exist $Q\in\R[1/p]$ and $c_0,c_1\in\Zp\langle x\rangle[1/p]$ with
\[
 A=\mathcal JQ+c_0(x)+r c_1(x).
\]
\end{lemma}
\begin{proof}
The leading term of $\mathcal J(r^m)$ in $r$ is $(m+3/2)r^{m+2}$. For $d\ge2$ divide $r^d$ successively using $m=d-2,\ldots,0$. All coefficients of the operator lie in $\Zp[x]$ and each division loses at most $v_p(2m+3)$. Thus quotient and remainder have valuations bounded below by
\[
 -\sum_{m=0}^{d-2}v_p(2m+3)\ge -d/(p-1)-\lfloor\log_p(2d)\rfloor .
\]
Indeed each power $p^j\le2d$ divides at most $d/p^j+1$ of the odd factors. Multiplying by $[r^d]A$ and summing over $d$, including the two trivial divisions, now converges in the coefficient norm by the strict slope in Lemma~\ref{units}. Translation in $r$ is continuous in that norm. This proves the identity.
\end{proof}

\begin{lemma}[Exact telescoping]\label{tele}
There is a series $Q\in p^e\R$, constant modulo $p^{e+1}$, such that for every $b\ge1$ and $x\in\Zp$,
\begin{equation}\label{big}
 \ph(x)^2 U_{pb}(2px)-U_b(2x)
 = b^3 t_b(2x) Q(x,b).
\end{equation}
\end{lemma}
\begin{proof}
Use the decomposition of Lemma~\ref{div}. Summing \eqref{blockeq} for $0\le r<b$ gives \eqref{big} with two extra terms on the right,
\[
 c_0(x) U_b(2x)+c_1(x)\sum_{r=0}^{b-1}r t_r(2x).
\]
To see the boundary explicitly, use the polynomial identity
\[
 (r+1)^3t_{r+1}(2x)=(r+1/2)(r+2x)(r+1-2x)t_r(2x).
\]
Thus $t_r(2x)\mathcal JQ$ is the difference of successive terms $r^3t_r(2x)Q(x,r)$. The initial term vanishes and the final one is $b^3t_b(2x)Q(x,b)$. This argument also holds when one of the factors vanishes. At any positive integer $x$ take $b=2x$. Both sums on the left are complete Legendre averages of odd degrees $2px-1,2x-1$ and vanish. Also $t_b(2x)=0$. The first moment in Lemma~\ref{leg} is nonzero, so $c_1(x)=0$ on all positive integers and therefore identically. Next take $x=a+1/2$ and $b=2a+1$ for an arbitrary integer $a\ge0$. Both averages are complete in even degrees. Lemmas~\ref{leg} and~\ref{units} show that the left side is zero, whereas $U_b(2x)=h_a^2\ne0$. This proves $c_0=0$ by translation. Thus $A=\mathcal JQ$.

If $Q\ne0$, put $v=v_p(Q)$ and reduce $p^{-v}Q$ modulo $p$. The result is a nonzero polynomial with leading homogeneous part $q$ of some total degree $d$. The top part of $p^{-v}\mathcal JQ$ modulo $p$ is exactly
$-4x^2r q$ in degree $d+3$, because translation preserves the highest homogeneous part. Indeed the leading cubic coefficient in the first term of $\mathcal J$ is $r(r+2x)(r-2x)=r^3-4x^2r$, and the second term cancels $r^3q$. The remaining polynomial is nonzero because $p$ is odd. If $v<e$, the bound on $A$ modulo $p^e$ would force this nonzero reduction of $p^{-v}A$ to have degree at most $e-1\le2$, contrary to $d+3\ge3$. Hence $v\ge e$. When $v=e$, its second degree bound implies $d=0$. This gives both assertions on $Q$, including the trivial case $Q=0$.
\end{proof}
\section{Normalization at the two boundaries}
We now keep every factor of the endpoint. In particular, no restriction on the carries in the multiplier is needed.

\begin{proof}[Proof of Theorem~\ref{full}]\phantomsection\label{pfull}
For $p\ge5$ put $x=b=n$ in Lemma~\ref{tele} and apply Lemma~\ref{bound}. By \eqref{endpoint},
\[
 S_{pn}-p^2 S_n=12p^2 n^5 h_n^2 t_n(2n)Q(n,n)
 =\frac{4p^2 n^5 A_n}{(-64)^n}Q(n,n).
\]
The required quotient is $4Q(n,n)/p^3$, integral and independent of $n$ modulo $p$. At $n=1$ use $A_1=48$, $S_1=3$ and Corollary~\ref{prime} to get $(-64)(-7\beta/2)/48=14\beta/3$. This proves Theorem~\ref{full}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{half}]\phantomsection\label{phalf}
Let $n=2a+1$, $h=(p-1)/2$, $x=-n/2$ and $b=a+1$. Lemma~\ref{units} gives $\ph(x)^2=h_{pa+h}^2/h_a^2$. The upper sum in \eqref{big} extends beyond $pa+h$. For $h<i<p$ write
\[
 Y_i=\frac{(pa+1/2)_i(-p(a+1))_i(1+p(3a+1))_i}{(1+pa)_i^3}.
\]
Removing the extra terms by the same factorization as in \eqref{blockeq}, we get
\begin{align*}
 T_{pn}-p^2T_n
 &=3p^2 n^2 h_a^2\left((a+1)^3 t_{a+1}(-n)Q(x,a+1)
    -t_a(-n)W(x,a)\sum_{h<i<p}Y_i\right).
\end{align*}
Here the two needed endpoint identities are
\[
 \frac{(a+1)^3t_{a+1}(-n)}{t_a(-n)}
 =-\frac{n(a+1)(3a+2)}2,\qquad
 h_a^2 t_a(-n)=\frac{A_a}{(-64)^a}\frac{3a+1}{a+1}.
\]
For the latter expand $t_a(-n)$ using $\binom{2a+1}a=nB_a/(a+1)$ and $\binom{3a+1}a=(3a+1)C_a/n$. In $Y_i$ the factor at index $h$ of the first rising factorial is $pn/2$, and the first factor of the second is $-p(a+1)$. All denominators are units. Thus
\[
 Z_i=\frac{Y_i}{p^2 n(a+1)}
\]
is integral and independent of $a$ modulo $p$ since the two factors cancel exactly and every other factor reduces to a constant. The quotient in Theorem~\ref{half} is
\[
 3(3a+1)\left(-\frac{3a+2}{2}\frac{Q(x,a+1)}{p^2}
                 -W(x,a)\sum_{h<i<p} Z_i\right).
\]
It is integral even at three, where its residue is zero as required. For $p>3$ the $Q$ term is zero modulo $p$, and $W\equiv1\pmod p$. Evaluate the expression in parentheses at $a=0$ using Corollary~\ref{prime}. Its residue is $2\chi_p\E_{p-3}$, giving Theorem~\ref{half}.
\end{proof}

\section{Examples and scope}
For $n=2$ one has $S_2=-135/4$ and
$(-64)S_2/(5\cdot 2^2 B_2^2)=3$. For $n=1$ the integer ratio is $1/4$, so Theorem~\ref{int} needs its lower bound. At $p=5$ and $n=1$ the residues of the full and half quotients are respectively $3$ and $4$ modulo five. Thus one cannot insert another factor of $p$ uniformly in either denominator. At the excluded full prime $p=3$ one has
\[
 \frac{(-64)(S_3-27)}{3^5 A_1}=-\frac{691}{192},
\]
which has negative valuation. These statements concern precisely the polynomial $P$ and base $-64$. The two-moment argument requires the nonzero odd first moment and the explicit even value of Lemma~\ref{leg}. No extension to general Watson parameters or to higher normalized digits is claimed.

\section{Code and reproducibility}
The computational supplement \cite{softwareSeries} contains the code and reference outputs for this paper in directory \texttt{C30}. From the archive root run \texttt{python3 replay.py --paper 30} with assertions enabled. The full archive, including the instructions for independent checks, is available at \href{https://doi.org/10.5281/zenodo.25704917}{doi:10.5281/zenodo.25704917}.

The accompanying \texttt{check.py} uses Python integer and rational arithmetic. It independently evaluates the original sums and the two finite boundary expressions, checks the terminating moments, tests the congruences including multipliers with carries, and computes the Bernoulli and Euler numbers by their defining recursions. It also verifies the block identity on signed integer arguments and the coefficient identity behind the Artin--Hasse product at finite order. The file \texttt{moments.py} verifies the binomial identities and derivative for $1\le m\le150$ and the two rational moments of Lemma~\ref{bc} at the 61 primes $5\le p<310$. The independent checks \texttt{audit\_symbolic.py} and \texttt{audit\_numeric.py} test the two shift ratios and evaluate normalized quotients with the prime factors removed before division. They include $24{,}902$ full lengths and $19{,}119$ half lengths. The archive gives the commands and reference output. The calculations for this article use a CPU. None is used as a premise of a proof.

\section*{Provenance statement}
ChatGPT and OpenAI Codex assisted with mathematical exploration, development of the arguments, drafting and computational checks. The text combines human writing and AI-generated material. Some parts of this contribution have been checked and understood by a human. No formal verification of the general arguments or independent peer review is claimed.


\begin{thebibliography}{99}
\bibitem{sun}
Z.-W. Sun, \emph{Open conjectures on congruences}, Nanjing Univ. J. Math. Biquarterly \textbf{36} (2019), no.~1, 1--99.
\href{https://doi.org/10.3969/j.issn.0469-5097.2019.01.01}{doi:10.3969/j.issn.0469-5097.2019.01.01}.
\bibitem{au}
K. C. Au, \emph{Multiple zeta values, WZ-pairs and infinite sums computations}, Ramanujan J. \textbf{66} (2025), art.~3.
\href{https://arxiv.org/abs/2212.02986v4}{arXiv:2212.02986v4}.
\bibitem{comp}
S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c,
\emph{Normalized dilations and Bernoulli corrections for two binomial sums of Sun}, Hexagon preprint (2026).
\href{https://hexagonmath.org/2612.09700v1}{Hexagon:2612.09700v1}.
\bibitem{softwareSeries}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{Computational supplement for six supercongruence papers on Sun's Conjectures 23, 30, 32, 49, 67 and 74},
version 1.0.0, Zenodo (2026).
\href{https://doi.org/10.5281/zenodo.25704917}{doi:10.5281/zenodo.25704917}.
\end{thebibliography}
\end{document}